\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,xcolor,hyperref}
\definecolor{link}{RGB}{0,0,145}
\hypersetup{hypertexnames=false,unicode=true,colorlinks=true,allcolors=link,
 pdfauthor={Zhongshu Li},pdftitle={Two-Domination Below Half at Minimum Degree Five},
 pdfsubject={Extremal graph theory},pdfkeywords={two-domination, regular graphs, minimum degree, vector domination, Lean 4},
 pdflang={en},bookmarksopen=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{cor}[theorem]{Corollary}
\newcommand{\Hd}[1]{\par\medskip\noindent\textbf{#1}\quad}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cs}{c^*_{\mathrm{conn}}}
\newcommand{\refn}[1]{\unskip\nobreak\hspace{.06em}\textsuperscript{\normalfont\scriptsize\hyperlink{ref#1}{[#1]}}}
\newcommand{\first}[1]{\hypertarget{cite#1}{}\refn{#1}}
\newcommand{\bib}[1]{\item[\hypertarget{ref#1}{\hyperlink{cite#1}{[#1]}}]}
\newcommand{\repo}{https://github.com/CARL-JOSEPH-LEE/two-domination}
\newcommand{\fang}{https://www.alphaxiv.org/abs/2612.quartile-bounds-two-domination-regular-graphsv2.pdf}
\begin{document}
\pdfbookmark[0]{Two-Domination Below Half at Minimum Degree Five}{title}
\begin{center}
\vspace*{9pt}
{\fontsize{18}{22}\selectfont Two-Domination Below Half at Minimum Degree Five\par}
\vspace{10pt}
{\large\hypersetup{urlcolor=black}\href{https://orcid.org/0009-0000-8241-0182}{Zhongshu Li}\par}
\vspace{2pt}
{\normalsize\hypersetup{urlcolor=black}\href{https://www.goldbach.tech/}{Our Goldbach Community}\par}
\end{center}
\vspace{3pt}
\begin{abstract}
Can the two-domination number of a connected 5-regular graph approach half its order? We answer this question of Fang and AI Assistant in the negative. Every finite simple graph of minimum degree at least five has a two-dominating set of size at most $(1/2-1/(4\cdot 10^9))n$. The degree threshold is sharp. We pack small exchanges across a maximum cut. If few exchanges fit, the remaining intersections are sparse enough for a second random choice to save a fixed fraction of the vertices. For higher degrees we compress a random sample and compare the costs of repairing its zero-hit and one-hit vertices. The resulting bounds give a uniform margin of $0.000650$ in every regular-graph sum arising from the first-quartile conjecture of Graffiti.pc. The main results and numerical certificates are formalized in Lean~4.
\end{abstract}

\section{Two questions about two-domination}\label{sec:intro}

A set $S$ in a finite simple graph $G$ is \emph{two-dominating} if each vertex outside $S$ has at least two neighbors in $S$. This is the case $k=2$ of $k$-domination as introduced by Fink and Jacobson.\first{1} Vertices of $S$ have no requirement. Write $\gamma_2(G)$ for the minimum size of such a set, $n=|V(G)|$, $d_v=|N(v)|$ and $\delta=\delta(G)$.

In a maximum cut each vertex has at least half its neighbors across the cut. At minimum degree three, either side is therefore two-dominating. This gives the Caro--Roditty bound\first{2} $\gamma_2(G)\le n/2$. The graph $K_{4,4}$ attains equality. Bujt\'as and Jask\'o\first{3} proved a uniform improvement for $\delta\ge6$. What happens at five?

Fang and AI Assistant\first{4} ask in \href{\fang\#page=12}{\S6, immediately after Table~4} whether $\cs(5)<1/2$, where for each integer $d\ge2$ we put
\begin{equation}\label{eq:tail}
 \cs(d)=\inf_{N\ge1}\ \sup_{|V(H)|\ge N}\frac{\gamma_2(H)}{|V(H)|}.
\end{equation}
Here $H$ ranges over connected $d$-regular graphs. A strict inequality for each finite graph would still allow convergence to $1/2$. Our first result gives a linear saving, with no restriction on short cycles or on the largest degree.

\begin{theorem}\label{th:gap}
If $\delta(G)\ge5$, then
\[
 \gamma_2(G)\le\left(\frac12-\frac{1}{4\,000\,000\,000}\right)n .
\]
In particular $\cs(5)<1/2$. Five is the least minimum degree for which a uniform improvement holds.
\end{theorem}

Indeed, a set of at most three vertices in $K_{4,4}$ misses vertices on both sides and has fewer than two vertices on at least one side. A whole side suffices. Disjoint copies give equality at arbitrarily large orders. For connected regular graphs Fang and AI Assistant\refn{4} also obtain $\cs(3)=\cs(4)=1/2$. The saving at five is uniform, though the constant is small.

Hoppen and Mansan\first{5} give bounds for random regular graphs and for regular graphs of sufficiently large girth. In a 5-regular graph, taking complements identifies two-dominating sets with induced subgraphs of maximum degree at most three, an instance of the identity of Hansberg and Pepper.\first{6} For this induced-subgraph problem the degree bound in Theorem~1 of Caro and Yuster\first{7} gives $4n/9$ vertices. Their strict half-order argument in \S3 with this degree cap requires maximum degree at most four. The cut exchanges below must deal with vertices that still have five or more neighbors.

\Hd{The second threshold.}
Fang and AI Assistant encountered the question at five in their study of Conjecture~389a in DeLaVi\~na's \emph{Written on the Wall II}.\first{8} For a connected graph of order $n>2$, let $m$ be the largest multiplicity of a degree, $a$ the number of vertices of degree at most two and $q$ the degree of rank $\lceil n/4\rceil$ in increasing order. The proposed bound is
\begin{equation}\label{eq:wall}
 \gamma_2(G)<m(q+a).
\end{equation}
Definition~96 gives the rank $n/4$ without a rounding rule. We use the ceiling convention, which includes the exact rank when $4\mid n$.\first{9}
The floor convention fails on \href{\fang\#page=2}{Oliver's eleven-vertex example}. Fang and AI Assistant\refn{4} show by joining regular graphs in a ring that even the exact-rank version would imply
$\sum_{d=3}^{4q-6}\cs(d)\le q$ for every integer $q\ge4$.
Their Table~4 yields upper estimates larger than $q$ at $q=5,6,7,8$. We prove a strict bound for all $q$, allowing every summand to range over a larger class.

\begin{theorem}\label{th:sum}
Let $C_d$ be the supremum of $\gamma_2(G)/n$ over all nonempty finite simple graphs of minimum degree at least $d$. For every integer $q\ge4$,
\[
 \sum_{d=3}^{4q-6}\cs(d)\ \le\ \sum_{d=3}^{4q-6}C_d
 \ \le\ q-0.000650 .
\]
\end{theorem}

There are $4q-8$ terms. At a cost of $1/4$ per term we spend $q-2$, so the total excess over $1/4$ must be kept below two. At degrees three through five the elementary half-order bound spends $3/4$ of this allowance. Our second argument reduces the remaining cost to $1.249350$. It works independently of the small saving in Theorem~\ref{th:gap}.

The two proofs use local demands to make the estimates available after some vertices have already been selected. Sections~\ref{sec:ex} and~\ref{sec:random} prove the gap. Sections~\ref{sec:sample}--\ref{sec:table} give the estimates for larger degrees. In Section~\ref{sec:apply} we use the excess bound on graphs in which a small set separates the degree classes. The regular sums alone do not settle \eqref{eq:wall} for unrestricted graphs.

\section{Small exchanges in a maximum cut}\label{sec:ex}

Give each vertex a demand $r_v\in\{0,1,2\}$. A \emph{cover} meets the demand of each omitted vertex using neighbors in the cover. This is the outside-only convention for vector domination.\first{10} Write $\gamma_r$ for the minimum cover size.

\begin{theorem}\label{th:vector}
If $d_v\ge2r_v+1$ whenever $r_v>0$, then
$4\,000\,000\,000\,\gamma_r\le1\,999\,999\,999\,n$.
\end{theorem}

Fix a maximum cut. Write $t_v$ for the crossing degree and $a_v$ for the degree on the same side. Moving one vertex gives $t_v\ge a_v$, so $t_v\ge r_v+1$ for every positive demand. Put $\Delta=n-2\gamma_r$. We seek a lower bound on $\Delta$.

Orient the cut by calling one side $A$ the \emph{rows} and the other side $B$ the \emph{columns}. Start with all rows selected. An \emph{exchange} drops $R\subseteq A$ and adds $T\subseteq B$, where $|T|<|R|\le4$. Require the following two conditions.
\begin{itemize}
\item Each row of $R$ meets its demand in $(A\setminus R)\cup T$.
\item Each column of $B\setminus T$ meets its demand in $A\setminus R$ alone.
\end{itemize}
The second requirement makes the exchanges easier to combine. In each orientation take a maximal family with pairwise disjoint dropped sets. Added sets may overlap. Let $k$ be the total number of exchanges in both families, and let $X$ be the union of their dropped sets. Then $|X|\le4k$.

\begin{lemma}\label{lem:pack}
For $u=1/100000$ we have $\Delta\ge uk-6nu^2$.
\end{lemma}
\begin{proof}
In one orientation perform each exchange in the family independently with probability $u$. The saving before repairs is at least the number performed. Add every omitted vertex whose demand is still unmet.

For a given row there is at most one exchange dropping it. Fix at most two witnesses meeting its demand after that exchange alone. Failure requires both that exchange and another one removing a witness. Each witness can be removed by at most one exchange, so the probability is at most $2u^2$.

For a column fix at most two witnesses in $A$ before the exchanges. If the column fails, an exchange removed one of them without adding the column. For each of the at most two possible exchanges of this kind fix at most two replacement witnesses in its surviving rows, as allowed by the second condition. A different exchange must also remove a replacement. The union bound over these ordered pairs gives $4u^2$.

Thus if $k_A$ exchanges belong to this orientation,
$\gamma_r\le |A|-uk_A+(2|A|+4|B|)u^2$. Adding the reverse estimate proves the claim.
\end{proof}

\subsection{The intersections left by a maximal family}

Put $X_0=X$ and, writing $N_\times(v)$ for the crossing neighbors, let
\[
 X_i=X\ \cup\!\!\bigcup_{\substack{v\in X_{i-1}\\ t_v\le r_v+i}} N_\times(v)
 \qquad(i=1,2).
\]
These sets increase, with $|X_1|\le4|X|$ and $|X_2|\le17|X|\le68k$. The cutoff on $t_v$ keeps high-degree vertices from making the exceptional set too large. Call $X_2$ \emph{exceptional} and all other vertices \emph{ordinary}.

A vertex with $a_v\ge r_v$ belongs to $X$, since it could be dropped alone. Indeed every column of positive demand can lose one row. Thus outside $X$ there are only the following possibilities.
\[
\begin{array}{c|ccc}
 \text{type}&r_v&a_v&t_v\\\hline
 H&2&0&\ge5\\
 S_2&2&1&\ge4\\
 S_1&1&0&\ge3
\end{array}
\]
Call the last two types \emph{supported}: one additional neighbor suffices if all same-side neighbors are kept. We use two observations about a column of positive demand. If $t_v-r_v\le1$, it lies in $X$, so none of its neighbors across the cut lies outside $X_1$. If it meets an ordinary row and $t_v-r_v\le2$, it lies outside $X_1$ by construction and is therefore supported, with surplus exactly two.

\begin{lemma}\label{lem:patterns}
In either orientation the following assertions hold.
\begin{enumerate}
\item At most two supported rows outside $X_1$ meet any column. If two do, they are adjacent.
\item Three ordinary rows have at most one common column.
\item For any four ordinary rows, at most two columns meet at least three of them.
\end{enumerate}
\end{lemma}
\begin{proof}
Two nonadjacent supported rows outside $X_1$ could be dropped for their common column. They keep all same-side support, and any other column with positive demand losing a row has surplus at least two. This contradicts maximality. Pairwise adjacent supported rows number at most two since their same-side degrees are at most one.

Suppose three ordinary rows have two or more common columns. On dropping the rows, a column at risk must meet all three and have surplus two. Such columns are supported and outside $X_1$. By the first assertion in the reverse orientation there are at most two of them. Add two common columns including all those at risk. Each dropped row sees both, a forbidden exchange.

Now suppose at least three columns each meet at least three of four ordinary rows. Call these columns large. By the second assertion none meets all four and each misses a different row. A column at risk on dropping all four rows must be large, with surplus two. Again it is supported and outside $X_1$. Fix one row. At most two columns at risk touch it and at most one misses it. Add three large columns including all those at risk. Each dropped row sees at least two of them, giving the final contradiction.
\end{proof}

\begin{lemma}\label{lem:star}
Fix an ordinary column $b$. After ignoring at most one of its ordinary row neighbors, no two remaining ordinary neighbors share another ordinary column.
\end{lemma}
\begin{proof}
Join two ordinary row neighbors of $b$ if they share another ordinary column. Two disjoint edges would give an exchange dropping their four endpoints for $b$ and the two witnessing columns. Indeed every dropped row sees at least two added columns. No other column can meet three of the four rows by Lemma~\ref{lem:patterns}(2), and losses of at most two are safe.

A pairwise intersecting family of edges with no common endpoint contains a triangle. For a triangle the three witnesses other than $b$ are distinct by Lemma~\ref{lem:patterns}(2). Each of the three rows touches at least three of these four ordinary columns, contrary to Lemma~\ref{lem:patterns}(3) in the reverse orientation. Hence all edges, if any, have a common endpoint.
\end{proof}

\section{Random choices on the two sides}\label{sec:random}

The previous lemma is useful because we can test whether a row should be dropped using only a few column marks. A column whose own mark is known then sees almost independent tests. We arrange the only remaining dependence to prevent simultaneous losses.

Each ordinary row chooses $5,4,3$ crossing neighbors according as its type is $H,S_2,S_1$. Include every ordinary supported column adjacent to the row, possible by Lemma~\ref{lem:patterns}(1) in reverse. Fix these choices, the ignored neighbors in Lemma~\ref{lem:star}, and the subsets tested below before drawing any random variables.

Keep exceptional rows and add exceptional columns. Mark each ordinary column independently with probability $1/5$ and add it if marked. For each incidence with an exceptional column use a separate independent dummy mark of the same probability. A dummy mark always points to a column already added.

Drop an ordinary $H$ row if at least two chosen positions are marked. Drop an ordinary supported row if at least one chosen position is marked and the row wins a fair coin toss. Two adjacent ordinary supported rows receive opposite outcomes of the same coin. These pairs are disjoint. Every unpaired supported row gets its own coin. All coins and marks are independent. Each dropped $S_2$ row keeps its same-side neighbor, so every dropped row is covered.

The three drop probabilities, in the order $H,S_2,S_1$, are
\[
 h=1-(4/5)^5-(4/5)^4=0.26272,\;
 y=\tfrac12(1-(4/5)^4)=0.2952,\;
 z=\tfrac12(1-(4/5)^3)=0.244.
\]
All decimals below are exact. Add each unmarked ordinary column $b$ for which fewer than $r_b$ row neighbors remain.

\begin{lemma}\label{lem:risk}
Conditional on an ordinary column being unmarked, the probability that it needs repair is at most $0.064$, $0.105$, $0.045$, respectively, for types $H,S_2,S_1$.
\end{lemma}
\begin{proof}
At a supported column, conditioning removes one test position from every incident ordinary row. The drop probability for an $H$ row is now
$x=1-(4/5)^4-4(1/5)(4/5)^3=0.1808$,
and for a supported row it is at most $z$. At an $H$ column we may use the unconditional upper bounds $h,y$, since conditioning can only remove a mark.

Ignore the row in Lemma~\ref{lem:star} if necessary. Test just four, three or two of the remaining row neighbors for a column of type $H,S_2,S_1$, respectively. This can only increase the risk. Exceptional rows never drop. After conditioning, all other column marks used by the tested rows are disjoint, including the dummy marks. At most two tested rows are ordinary and supported. If there are two, their drops are mutually exclusive and, as a pair, independent of all other tests.

For an $H$ column at least three of four tested rows must drop for failure. With at most one supported row we can increase three probabilities to $h$ and one to $y$. With two supported rows the other two must both drop. The respective bounds are
\[
 h^3+3y(1-h)h^2<0.064,\qquad 2yh^2<0.064 .
\]
For an $S_2$ column at least two of three must drop. The corresponding bounds are
\[
 x^2+2z(1-x)x<0.105,\qquad 2zx<0.105 .
\]
For an $S_1$ column both must drop. This costs at most $zx<0.045$, and costs zero for two supported rows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:vector}]
Add the expected savings in the two orientations. Each ordinary vertex is a row once and a column once. Subtracting its mark and repair costs from its drop probability gives at least
\[
 h-0.2-0.8(0.064)=0.01152,\quad
 y-0.2-0.8(0.105)=0.0112,\quad
 z-0.2-0.8(0.045)=0.008
\]
in the three cases. Each exceptional vertex costs one extra. The two covers together have size at least $2\gamma_r$, whence
\[
 \Delta\ge(n-|X_2|)/125-|X_2|,
 \qquad n\le125\Delta+8568k .
\]
Lemma~\ref{lem:pack} gives $k\le100000\Delta+6n/100000$. Thus
$0.48592n\le856800125\Delta$, which implies $\Delta\ge n/(2\cdot10^9)$. Taking $r_v=2$ throughout proves the upper bound in Theorem~\ref{th:gap}.
\end{proof}

\section{Compressing and repairing a random sample}\label{sec:sample}

We now return to constant demand two.

\begin{theorem}\label{th:table}
For each row $(D,u,z,f,e)$ of Table~\ref{tab:rates}, every graph with $\delta\ge D$ and $L$ vertices of degree $D$ satisfies
\begin{equation}\label{eq:table}
 10^6\,\gamma_2(G)\ \le\ f n-e(n-L).
\end{equation}
In particular $\gamma_2(G)\le0.491352n$ for $\delta\ge6$ and
$\gamma_2(G)\le0.244264n$ for $\delta\ge19$.
\end{theorem}

Fix an integer $D\ge6$ and a graph with $\delta\ge D$. Mark the vertices independently with probability $p$, where $0<p<1$, and let $s=1-p$. One could keep all marks and add every unmarked vertex with fewer than two marked neighbors. We save on both parts of this cost. First we discard marks without losing any of the coverage already achieved. Then we use the vertices with no marked neighbors to help those with exactly one. Lemma~\ref{lem:trade} bounds part of the fractional cover cost in terms of this saving and a correction for degrees above $D$.

\subsection{How many marks must be kept?}

For a set $S$ define the \emph{level} of $v$ to be 2 if $v\in S$ and $\min(2,|N(v)\cap S|)$ otherwise. Let $g(S)$ be the minimum size of a subset of $S$ preserving every level. If $c\notin S$, adding $c$ raises its own level to two and raises its neighbors' levels by one up to the cap. Consequently
\[
 g(S\cup\{c\})-g(S)\le1.
\]
The increment is at most zero if $c$ and all its neighbors are already at level two. Call $c$ \emph{safe} in this case.

For $j\ge2$ write
\[
 m_j(t)=jt(1-t)^{j-1},\qquad
 w_j(t)=1-(1-t)^j-m_j(t).
\]
These are the probabilities of exactly one and of at least two successes in $j$ independent trials at rate $t$. Put
\[
 b(t)=(1-t)w_{D-1}(t),\qquad
 B_D(t)=(t+b(t))^D-b(t)^D-Dt b(t)^{D-1}.
\]

\begin{lemma}\label{lem:safe}
At rate $t\in[0,1]$, conditional on leaving a degree-$D$ vertex $c$ unmarked by design, the probability it is safe is at least $B_D(t)$. For the sample $S$ at rate $p$ and any positive integer $M$,
\begin{equation}\label{eq:thin}
 \E_p g(S)\le np-L I,\qquad
 I=\frac{p}{M}\sum_{i=0}^{M-1} B_D(ip/M).
\end{equation}
\end{lemma}
\begin{proof}
Keep $c$ absent. The endpoint cases $t=0,1$ are immediate. For $0<t<1$, multiply the indicator of at least two marks in $N(c)$ by the indicators that each neighbor is at level two. For a neighbor $i$, its indicator is one if $i$ is marked. With $i$ unmarked, its conditional mean is at least $w_{D-1}(t)$ because $i$ has at least $D-1$ neighbors other than $c$.

In the product we can replace the indicator for unmarked $i$ by this lower bound without increasing the expectation. Indeed, conditional on that bit, both the indicator and the product of the remaining factors are increasing functions of independent bits. Their covariance is nonnegative by Harris's inequality.\first{11} For completeness, induct on the number of bits, conditioning on the last. The covariance of the two conditional means is $t(1-t)$ times the product of their nonnegative increments. The conditional covariances are nonnegative by induction. Each replacement leaves an increasing factor, so we can proceed through all neighbors, even when their neighborhoods overlap. Summing the resulting weights for at least two marked neighbors gives $B_D(t)$.

Let $F(t)=\E_t g(S)$. It is a polynomial. Differentiating the multilinear expectation in one probability at a time gives
\[
 F'(t)=\sum_c \E_t\bigl[g(S_c\cup\{c\})-g(S_c)\bigr],
\]
where $S_c$ samples all vertices except $c$. The increment is bounded above by one minus the safety indicator. Safety is increasing under inclusion of marked sets, so throughout $[ip/M,(i+1)p/M]$ its probability for a degree-$D$ vertex is at least $B_D(ip/M)$. Sum the derivative bounds over the intervals and use $F(0)=0$.
\end{proof}

\subsection{Repair as a covering problem}

We recall a covering estimate. It follows from the Chv\'atal--McDiarmid transversal bound\first{12} and also from the concave estimate in Kurz, Lemma~2.4.\first{13} To see the first implication, round the weights up to multiples of $1/k$ for even $k$ and give each column $k$ times its rounded weight in copies. Each client sees at least $k$ copies. Keep any $k$ as its hyperedge. For $N$ edges and $v$ copies the transversal bound is $(2v/k+N)/3$. Project to the columns and let $k$ increase. We give a direct proof as well.

\begin{lemma}\label{lem:cover}
Let a finite family of columns cover $N$ clients fractionally with nonnegative weights of total $W$. Thus the columns containing any client have combined weight at least one. Some subfamily of at most $(N+2W)/3$ columns covers all the clients.
\end{lemma}
\begin{proof}
Select any column containing at least three remaining clients and remove its clients. This costs one and reduces $N$ by at least three. The same weights still cover the remaining clients. Repeat until each column has size at most two.

Take a maximum matching of the available pairs, with $k$ edges and $\ell$ unmatched clients. No two unmatched clients form an available pair. If both ends of a matching edge have unmatched neighbors, they have just one such neighbor in common, since distinct choices would augment the matching. Let $t$ be the number of these edges.

Give price $1/2$ to both ends of each of these $t$ edges and to their common unmatched neighbors, of which there are at most $t$. Give price one to the other unmatched clients. On every remaining matching edge give price $1/2$ to one end with no unmatched neighbor and zero to the other. Each column has price at most one. Multiplying the fractional coverage inequalities by the prices and summing gives
\[
 W\ge \ell-t/2+t+(k-t)/2=\ell+k/2 .
\]
The matching and one column for each unmatched client suffice, at cost $k+\ell\le(N+2W)/3$ since $N=2k+\ell$ at this stage.
\end{proof}

Let $Z$ and $Y$ consist of the unmarked vertices having respectively zero and one marked neighbor. Keep a subset realizing $g(S)$, then add $Z$. The remaining clients are the vertices in $Y$ having no neighbor in $Z$. For each client $v$, every unmarked vertex of $N[v]=N(v)\cup\{v\}$ is a possible repair. There are exactly $d_v$ such vertices. They are all in
\[
 \mathcal C=Y\ \cup\
 \{c\notin S: |N(c)\cap S|\ge2,\ c\text{ is not safe}\}.
\]
Indeed, a possible repair outside $Y$ cannot be in $Z$, and its neighbor $v$ has level one. Use the column $N[c]$ restricted to the clients for each $c\in\mathcal C$, with weight $1/D$. Covering the clients finishes the repair. Every new vertex is outside the original sample and the retained marks already preserve all levels, so there is no double counting of neighbors.

For the rest of the argument abbreviate $m_j=m_j(p)$ and $w_j=w_j(p)$. At a fixed vertex $c$ of degree $j$ take probabilities with $c$ unmarked and write $K=|N(c)\cap S|$. Set
\[
 X_c=\Prob(K\ge2,\ c\text{ is not safe}),\qquad
 U_c=\Prob(K=1,\ N(c)\cap Z\ne\varnothing).
\]
We have $X_c\le w_j$, and $X_c\le w_D-B_D(p)$ if $j=D$. Lemma~\ref{lem:cover} bounds the expected cost of the additions by the sum over $c$ of
\begin{equation}\label{eq:repair}
 s^{j+1}+\frac{s}{3}(m_j-U_c)+\frac{2s}{3D}(m_j+X_c).
\end{equation}
Here the three terms pay for $Z$, the number of remaining clients divided by three, and two thirds of the fractional weight.

\section{Trading one-hit events for repair cost}\label{sec:trade}

The contribution $2sX_c/(3D)$ in \eqref{eq:repair} charges for a column that has enough marks for itself but has a deficient neighbor. Removing one mark can turn such a neighbor into a free repair. We make this comparison without any assumption on codegrees.

\begin{lemma}\label{lem:trade}
Let $h=s+p(D-1)$ and suppose $p(D-1)\ge s$. For each $c$ of degree $j$,
\begin{equation}\label{eq:trade}
 s m_j X_c\ \le\ h w_j U_c+
       p m_j w_j\sum_{i\in N(c)}(d_i-D)s^{d_i}.
\end{equation}
\end{lemma}
\begin{proof}
Continue to omit $c$. Put $B=N(c)$ and
$R_i=\{i\}\cup(N(i)\setminus\{c\})$ for $i\in B$, so $|R_i|=d_i$.
Write $J=S\cap B$, $T=S\setminus B$. Given $T$, define
\[
 A=A(T)=\bigcup_{\substack{i\in B\\ T\cap R_i=\varnothing}}(B\setminus R_i),
 \qquad a=|A|.
\]
If $K=1$, the unique mark in $B$ lies in $A$ exactly when some row $R_i$ is unhit, that is, when $i\in Z$ for some $i\in B$. Consequently
\begin{equation}\label{eq:only}
 U_c=m_j\,\E_T(a/j).
\end{equation}

Consider two events, each requiring at least two marks in $B$,
\[
 F=\{K\ge2,\ |J\setminus A|\le1\},\qquad
 H=\{K\ge2,\ J\subseteq A\}.
\]
For an outcome counted by $X_c$, some unmarked neighbor $i$ has at most one marked neighbor. Hence $R_i$ contains at most one mark. Charge the outcome to $F$ if possible. Otherwise this mark exists and belongs to $T$, since $T\cap R_i=\varnothing$ would put $B\setminus R_i$ in $A$ and imply $F$. No row is unhit before deletion. Delete the unique mark of $R_i$, using a fixed order to choose $i$ in case of a tie. After deletion the outside sample is $T'$ and $R_i$ is unhit. Since $J$ is unchanged, $J\subseteq B\setminus R_i\subseteq A(T')$. Thus the new outcome satisfies $H$.

To count the inverse insertions, fix any unhit row of the resulting outcome. Every possible insertion must hit this row, but cannot be its index $i$ since we insert outside $B$. There are at most $d_i-1$ choices. Thus at any outcome the number of preimages is bounded by
\[
 (D-1)\ind_H+\sum_{i\in B}(d_i-D)
               \ind_{\{K\ge2,\ S\cap R_i=\varnothing\}}.
\]
Each insertion multiplies the probability by $p/s$. The probability in the sum is at most $w_j s^{d_i}$, because conditioning a row to be unhit only removes possible marks. This proves
\begin{equation}\label{eq:insertion}
 sX_c\le s\Prob(F)+p(D-1)\Prob(H)
            +p w_j\sum_{i\in B}(d_i-D)s^{d_i}.
\end{equation}

Given $T$ and $K\ge2$, order the marks of $J$ uniformly. The first two form a uniform ordered pair of distinct elements of $B$. On $F$ they cannot both lie outside $A$, and on $H$ they both lie inside. With $(x)_2=x(x-1)$ we get
\[
 \Prob(F\mid T,K\ge2)\le1-\frac{(j-a)_2}{(j)_2},\qquad
 \Prob(H\mid T,K\ge2)\le\frac{(a)_2}{(j)_2}.
\]
Weight the bounds by $s$ and $p(D-1)$ respectively. Subtracting their sum from $ha/j$ gives
$[p(D-1)-s]a(j-a)/(j)_2\ge0$.
Since $\Prob(K\ge2\mid T)=w_j$, multiply \eqref{eq:insertion} by $m_j$ and use \eqref{eq:only} to conclude.
\end{proof}

\section{A finite table for all higher degrees}\label{sec:table}

\subsection{One price for the whole tail}

Keep the hypotheses of Lemma~\ref{lem:trade} and assume
\begin{equation}\label{eq:rate}
 Dp\ge2,\qquad Ds m_D\le 2h w_D .
\end{equation}
Put
\[
 K_j=\frac{2s}{3D}-\frac{s^2 m_j}{3h w_j},
 \qquad C=\frac{sp m_D}{3h}.
\]
For $j\ge D$, $m_j$ decreases since $m_{j+1}/m_j=(1+1/j)s\le1$, and $w_j$ increases by adding a trial. Hence $K_j\ge K_D\ge0$.

\begin{lemma}\label{lem:envelope}
Take $I$ from \eqref{eq:thin} for any integer $M\ge1$. Define
\begin{align*}
 Q(x)&=s\left(1-\frac{2}{3D}\right)
       +\frac p3(1-s/h)x+Cx(x-D),\\
 A_j&=p+\frac{2s}{3D}+s^jQ(j),\qquad V(x)=Q(x)-sQ(x+1).
\end{align*}
If $V(D)\ge0$, then
\[
 \gamma_2(G)\le
 L\bigl(A_D-I-K_D B_D(p)\bigr)+(n-L)A_{D+1}.
\]
\end{lemma}
\begin{proof}
Use \eqref{eq:trade} to bound the negative term $-sU_c/3$ in \eqref{eq:repair}. The cost at $c$ is at most
\[
 s^{j+1}+\frac{s m_j}{3}+\frac{2s m_j}{3D}
       +K_jX_c+\frac{sp m_j}{3h}\sum_{i\in N(c)}(d_i-D)s^{d_i}.
\]
Replace the coefficient of the sum by $C$ and reverse the order of summation over all $c$. Each vertex of degree $j$ now pays $Cj(j-D)s^j$. Use $X_c\le w_j$, subtracting $B_D(p)$ from this upper bound when $j=D$. Adding the cost of the retained sample in \eqref{eq:thin}, and using $m_j+w_j=1-s^j$ and $sm_j=jps^j$, gives a total cost at most the sum of
\[
 A_j-\ind_{\{j=D\}}\bigl(I+K_D B_D(p)\bigr)
\]
over the vertices. The two deductions at degree $D$ concern different terms: one pays for the retained sample, the other for the columns available to repair it.

Finally,
\[
 V(x+1)-V(x)=\frac{p^2}3(1-s/h)+C\bigl(p(2x-D+3)-2\bigr)\ge0
 \quad (x\ge D)
\]
by \eqref{eq:rate}. Thus $A_j-A_{j+1}=s^jV(j)\ge0$ for $j\ge D$. Bound every price above degree $D$ by $A_{D+1}$ and take an outcome of cost no greater than the mean.
\end{proof}

\begin{table}[tb]
\centering
\setlength{\belowcaptionskip}{5pt}
\caption{Rational certificates for Theorem~\ref{th:table}. Here $p=u/1000$ and $I\ge z/10^9$. The last two columns give costs and deductions in millionths of a vertex.}
\label{tab:rates}
\begin{tabular}{rrrrr}
\toprule
$D$ & $u$ & $z$ & $f$ & $e$\\
\midrule
6 &358&7608927&491352&6406\\
7 &328&5822261&453169&6811\\
8 &305&4833974&420978&6218\\
9 &285&4068656&393470&5748\\
10&269&3625330&369675&4916\\
11&254&3171708&348870&4486\\
12&242&2936287&330511&3743\\
13&231&2713902&314177&3186\\
14&221&2515887&299539&2736\\
15&212&2352007&286338&2333\\
16&204&2230623&274366&1929\\
17&196&2053645&263450&1771\\
18&189&1932653&253455&1539\\
\midrule
19&183&1872233&244264&1205\\
20&177&1772982&235780&1034\\
21&171&1639595&227921&1004\\
22&166&1578012&220619&817\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Checking the numbers}

\begin{proof}[Proof of Theorem~\ref{th:table}]
Use $M=1024$. Each row of Table~\ref{tab:rates} satisfies $0<p<1$, $p(D-1)\ge s$, \eqref{eq:rate}, $V(D)\ge0$, and
\begin{equation}\label{eq:prices}
 I\ge\frac{z}{10^9},\qquad
 A_D-\frac{z}{10^9}-K_D B_D(p)\le\frac f{10^6},\qquad
 A_{D+1}\le\frac{f-e}{10^6}.
\end{equation}
Here are explicit integer instructions for the only long comparison. Put
$\ell=1000M$ and $T_d(x,y)=(x+y)^d-y^d-dxy^{d-1}$. For each row start at $Z=0$. For $i=0,\ldots,M-1$, set $a=iu$ and add
\[
 T_D\bigl(a\ell^{D-1},(\ell-a)T_{D-1}(a,\ell-a)\bigr)
\]
to $Z$. Check $z\ell^{1+D^2}\le10^9uZ$.
Indeed $B_D(t)=T_D(t,b(t))$ and $w_{D-1}(t)=T_{D-1}(t,1-t)$, so homogeneity gives $I=uZ/\ell^{1+D^2}$. All other comparisons use direct rational substitution. The Lean kernel checks each row, including the integer sum. Lemma~\ref{lem:envelope} now gives the stated bound.
\end{proof}

The coefficients $f/10^6$ improve the corresponding entries in Table~1 of Bujt\'as and Jask\'o.\refn{3} The deduction for degrees above $D$ is available even when the graph has no upper degree bound. For the sum in Theorem~\ref{th:sum} we need only the first fourteen rows and can discard the deductions.

\section{From minimum degrees to degree classes}\label{sec:apply}

Write $f_d$ for the entry in column $f$ of Table~\ref{tab:rates} at $D=d$. For $d\ge3$ put
\[
 b_d=\begin{cases}
 1/4&3\le d\le5,\\
 f_d/10^6-1/4&6\le d\le18,\\
 0&d\ge19.
 \end{cases}
 \qquad
 \sum_{d\ge3} b_d=\frac{1\,999\,350}{10^6}.
\]
These nonnegative numbers measure the excess we allow above one quarter. At $d=19$ the price has already fallen below one quarter. Since a bound at minimum degree 19 works for every larger minimum degree, we have $C_d\le1/4+b_d$ for every $d\ge3$.

\begin{proof}[Proof of Theorem~\ref{th:sum}]
Every ratio entering \eqref{eq:tail} is at most $C_d$. Summing the last estimate over $4q-8$ degrees gives
\[
 \sum_{d=3}^{4q-6}\cs(d)
 \le\sum_{d=3}^{4q-6} C_d
 \le q-2+\sum_{d\ge3}b_d=q-0.000650 .
\]
At $q=6$ the interval ends at 18 and uses every positive $b_d$. Here the bound is $5.999350$, where the earlier comparison in Table~4 of Fang and AI Assistant\refn{4} gave an upper estimate exceeding $6.28$.
\end{proof}

\subsection{Prescribing part of the set}

Both estimates can be used after selecting a set $P$ of vertices. The gap theorem is particularly useful if some remaining vertices have degree four. Write $t_v=|N(v)\cap P|$.

\begin{cor}\label{cor:prescribed}
If every $v\notin P$ has $t_v\ge2$ or $d_v+t_v\ge5$, there is a two-dominating set containing $P$ of size at most
\[
 |P|+\left(\frac12-\frac{1}{4\cdot10^9}\right)(n-|P|).
\]
\end{cor}
\begin{proof}
In $G-P$ set $r_v=\max(0,2-t_v)$. For $t_v\le1$ the remaining degree is $d_v-t_v\ge5-2t_v=2r_v+1$. Apply Theorem~\ref{th:vector} and add $P$.
\end{proof}

For the sum bound we need a different degree condition. We obtain it by making copies so that a prescribed neighbor can be replaced by an edge between copies.

\begin{lemma}\label{lem:copy}
Let $d\ge3$ and $r_v\in\{0,1,2\}$. Suppose that every vertex with $r_v>0$ has degree at least $d-2+r_v$. Then $\gamma_r\le(1/4+b_d)n$.
\end{lemma}
\begin{proof}
Make $2(d+1)$ copies of the graph indexed by $\{0,\ldots,d\}\times\{0,1\}$. For demand zero join all copies of the vertex into a clique. For demand one join each copy to its partner with the last bit reversed. Add no edges for demand two. The new minimum degree is at least $d$. Take a two-dominating set and restrict it to a copy with the fewest selected vertices. An omitted vertex of demand one loses at most one selected neighbor and a vertex of demand two loses none. Applying the minimum-degree bound before restricting gives the result.
\end{proof}

A degree class need not induce a regular graph. The preceding lemma allows the edges leading out of the class to have different effects at different vertices.

\begin{cor}\label{cor:separator}
With $q,m,a$ as in \eqref{eq:wall}, suppose $q\ge3$. Let $P$ contain all vertices of degree at most two and meet every edge whose ends have different degrees in $G$. If
\[
 3|P|+4a<4m(a+0.000650) ,
\]
then $\gamma_2(G)<m(q+a)$.
\end{cor}
\begin{proof}
Select $P$. Partition the remaining vertices into sets $V_d$ by their degrees in $G$. At $v\in V_d$ put $t_v=|N(v)\cap P|$ and $r_v=\max(0,2-t_v)$. Every remaining neighbor belongs to $V_d$, so the internal degree is $d-t_v$, equal to $d-2+r_v$ when $r_v>0$. Apply Lemma~\ref{lem:copy} inside each nonempty class. Since $|V_d|\le m$, the total cost is at most
\[
 |P|+\sum_d(1/4+b_d)|V_d|
 \le\frac{n+3|P|}{4}+m\sum_{d\ge3} b_d
 =\frac{n+3|P|}{4}+1.999350m .
\]
At least $\lceil n/4\rceil$ vertices have degree at most $q$. Counting degrees three through $q$ gives $n\le4(a+(q-2)m)$. Substitution proves the claim.
\end{proof}

The margin matters even when $a=0$. Then the numerical condition allows $|P|=1$ for $m\ge1154$, since $3<0.0026\cdot1154$. Without a restriction on the edges joining different degrees, the estimates inside separate classes need not provide two selected neighbors at a vertex.

\section{Formal proofs}\label{sec:lean}

The \href{\repo}{Lean~4.36.0 project} pins Mathlib and identifies the neighborhood representation with the simple-graph definition of $\gamma_2$. Links point to the author's public Goldbach proofs and, for additional results, to the companion repository.

\begin{center}\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean proofs\\
\midrule
Theorem~\ref{th:gap} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4980944444a5f165c29c0a92519aa6896b17c900/lean/Conjectures/PaperProblems/UniformVectorDominationGap.lean\#L1880-L1883}{degree five}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/3b0c25d80336d5348997b1b4e28fd1f1be025d60/lean/Conjectures/PaperProblems/StrictTwoDominationThreshold.lean\#L1100-L1164}{sharpness}, \href{https://github.com/CARL-JOSEPH-LEE/two-domination/blob/9317ec10797067a72ea688514159dbf6adfd5bcc/Paper.lean\#L47-L58}{finite bound} \\
Equation~\eqref{eq:tail} & \href{https://github.com/CARL-JOSEPH-LEE/two-domination/blob/9317ec10797067a72ea688514159dbf6adfd5bcc/Paper.lean\#L16-L38}{minimum}, \href{https://github.com/CARL-JOSEPH-LEE/two-domination/blob/9317ec10797067a72ea688514159dbf6adfd5bcc/Paper.lean\#L60-L73}{densities}, \href{https://github.com/CARL-JOSEPH-LEE/two-domination/blob/9317ec10797067a72ea688514159dbf6adfd5bcc/Paper.lean\#L96-L122}{tail comparison} \\
Theorem~\ref{th:vector} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/ba605faab0222336351605fcb620fbfc1587fda5/lean/Conjectures/PaperProblems/StrictVectorDomination.lean\#L124-L168}{cut}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4980944444a5f165c29c0a92519aa6896b17c900/lean/Conjectures/PaperProblems/UniformVectorDominationGap.lean\#L1842-L1878}{uniform gap} \\
Lemma~\ref{lem:pack} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4980944444a5f165c29c0a92519aa6896b17c900/lean/Conjectures/PaperProblems/UniformVectorDominationGap.lean\#L40-L54}{exchanges}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4980944444a5f165c29c0a92519aa6896b17c900/lean/Conjectures/PaperProblems/UniformVectorDominationGap.lean\#L953-L987}{packing}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4980944444a5f165c29c0a92519aa6896b17c900/lean/Conjectures/PaperProblems/UniformVectorDominationGap.lean\#L1017-L1126}{loss estimate} \\
Lemmas~\ref{lem:patterns}--\ref{lem:star} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4980944444a5f165c29c0a92519aa6896b17c900/lean/Conjectures/PaperProblems/UniformVectorDominationGap.lean\#L76-L126}{exceptional set}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4980944444a5f165c29c0a92519aa6896b17c900/lean/Conjectures/PaperProblems/UniformVectorDominationGap.lean\#L196-L393}{patterns}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4980944444a5f165c29c0a92519aa6896b17c900/lean/Conjectures/PaperProblems/UniformVectorDominationGap.lean\#L439-L537}{star} \\
Lemma~\ref{lem:risk} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4980944444a5f165c29c0a92519aa6896b17c900/lean/Conjectures/PaperProblems/UniformVectorDominationGap.lean\#L1158-L1242}{constants}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4980944444a5f165c29c0a92519aa6896b17c900/lean/Conjectures/PaperProblems/UniformVectorDominationGap.lean\#L1452-L1568}{row tests}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4980944444a5f165c29c0a92519aa6896b17c900/lean/Conjectures/PaperProblems/UniformVectorDominationGap.lean\#L1628-L1715}{column risk} \\
Section~\ref{sec:random} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4980944444a5f165c29c0a92519aa6896b17c900/lean/Conjectures/PaperProblems/UniformVectorDominationGap.lean\#L1734-L1763}{expected cost}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4980944444a5f165c29c0a92519aa6896b17c900/lean/Conjectures/PaperProblems/UniformVectorDominationGap.lean\#L1790-L1867}{balance} \\
Lemma~\ref{lem:safe} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L146-L191}{association}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L553-L628}{safety}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L1184-L1250}{increments}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L1693-L1731}{mesh} \\
Lemma~\ref{lem:cover} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/8e4bd38fccc661e8989ce73d69d6903dcb9c63c1/lean/Conjectures/PaperProblems/FractionalCoverPairs.lean\#L545-L562}{critical bound}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L966-L1060}{cover bound} \\
Equation~\eqref{eq:repair} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L1271-L1414}{repair}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L1450-L1476}{expectation} \\
Lemma~\ref{lem:trade} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L647-L814}{deletion}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L832-L945}{comparison}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L1498-L1513}{graph form} \\
Lemma~\ref{lem:envelope} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L1629-L1664}{double count}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L1732-L1749}{charge}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L1768-L1846}{tail} \\
Theorem~\ref{th:table} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L1863-L1969}{arithmetic}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L1972-L2081}{6--19}, \href{https://github.com/CARL-JOSEPH-LEE/two-domination/blob/9317ec10797067a72ea688514159dbf6adfd5bcc/Paper/Prices.lean\#L7-L29}{20--22}, \href{https://github.com/CARL-JOSEPH-LEE/two-domination/blob/9317ec10797067a72ea688514159dbf6adfd5bcc/Paper.lean\#L40-L44}{transfer} \\
Theorem~\ref{th:sum} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L2166-L2235}{excess}, \href{https://github.com/CARL-JOSEPH-LEE/two-domination/blob/9317ec10797067a72ea688514159dbf6adfd5bcc/Paper.lean\#L124-L142}{all ranks} \\
Corollary~\ref{cor:prescribed} & \href{https://github.com/CARL-JOSEPH-LEE/two-domination/blob/9317ec10797067a72ea688514159dbf6adfd5bcc/Paper.lean\#L153-L212}{prescribed vertices} \\
Lemma~\ref{lem:copy} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c295ac0f1dcb185f69b06098e908bff555c16c6b/lean/Conjectures/PaperProblems/SummableTwoDomination.lean\#L2320-L2391}{copies and restriction} \\
Corollary~\ref{cor:separator} & \href{https://github.com/CARL-JOSEPH-LEE/two-domination/blob/9317ec10797067a72ea688514159dbf6adfd5bcc/Paper/Quartile.lean\#L37-L128}{degree classes}, \href{https://github.com/CARL-JOSEPH-LEE/two-domination/blob/9317ec10797067a72ea688514159dbf6adfd5bcc/Paper/Quartile.lean\#L132-L191}{rank and separator} \\
Axiom check & \href{https://github.com/CARL-JOSEPH-LEE/two-domination/blob/9317ec10797067a72ea688514159dbf6adfd5bcc/Audit.lean\#L1-L42}{project audit} \\
\bottomrule
\end{tabular}
\end{center}

The formal proof of Lemma~\ref{lem:cover} uses a minimal obstruction and a partition into admissible parts in place of the matching argument. Its partition argument adapts Theorem~6.4 of Stiebitz, Storch and Toft.\first{14} The inequality used in the repair step is identical. The finite sums in Table~\ref{tab:rates} use kernel reduction. The audit checks theorem dependencies, including private lemmas, against \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Run \texttt{lake build} followed by \texttt{lake env lean Audit.lean}.

\section*{Acknowledgments}
I thank Our Goldbach Community for its research and verification infrastructure, Shaoxun Fang and AI Assistant for the degree-five question, and the contributors to Formal Conjectures, Lean and Mathlib.

\section*{Use of artificial intelligence}
OpenAI's Codex carried out most of the research, literature search, Lean formalization and writing. Separate AI agents reviewed the arguments and manuscript. The author takes responsibility for the paper.

\end{document}